\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs}
\usepackage[letterpaper,left=1.1in,right=1.1in,top=1.04in,bottom=1.05in,headheight=14pt,headsep=19pt,footskip=28pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,tikz}
\usepackage[unicode,bookmarksopen,colorlinks]{hyperref}
\definecolor{ink}{HTML}{173451}
\definecolor{sea}{HTML}{00685E}
\definecolor{mauve}{HTML}{854020}
\definecolor{muted}{HTML}{43566C}
\hypersetup{pdftitle={Position-Free Match3 Counting by Input Diversity},pdfsubject={Depth and exact counting in position-free attention},linkcolor=ink,citecolor=sea,urlcolor=sea}
\makeatletter
\def\ps@research{%
\def\@oddhead{\small\sffamily\color{muted}POSITION-FREE MATCH3\hfill Input diversity and exact counts}%
\def\@oddfoot{\small\sffamily\color{muted}Match3\quad\textperiodcentered\quad December 2026\hfill\thepage}%
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\sect}[1]{\newpage\section[#1]{\color{ink}#1}}
\newcommand{\lead}[1]{\par\smallskip{\sffamily\bfseries\color{sea}#1}\enspace}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\fl}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\rr}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\eps}{\varepsilon}
\newcommand{\refguide}[1]{\par\vfill{\color{ink!25}\hrule}\smallskip{\small\raggedright\color{muted}\textsf{\textbf{Proof guide}}\enspace #1\par}}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\repourl}{https://github.com/georgevenven/Match3-Research/tree/e84c39477b8cee19325fa1ff3a65acdac42edbd2}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\begin{document}
\thispagestyle{empty}
{\sffamily\bfseries\small\color{sea} COMPUTATIONAL COMPLEXITY \quad / \quad DECEMBER 2026}\par
\vspace{9pt}
{\sffamily\bfseries\fontsize{23}{27}\selectfont\color{ink}Position-Free Match3 Counting\\by Input Diversity\par}
\vspace{12pt}
{\small
\textbf{Abstract.}
Given \(N\) residues modulo \(M\), how much attention is needed to count the ordered pairs completing each row to a zero sum? Without positions, all copies of a symbol share one state. Five layers can use the \(D\) distinct states either to search sorted blocks or to distribute Fourier frequencies. We determine the least capacity covering a promised interval of \(D\) under these two tests.
For \(M=2N\) and distinct inputs, the optimal one-layer cost in heads times width times scalar bits is \(\Theta(N)\) with monotonically quantized exact means. Five layers suffice at \(O(\log^4 N)\) total cost. At \(M=3N\) the same gap holds even for Boolean answers on distinct inputs. The matching one-layer upper bound encodes a histogram by sums of small digits. Our networks allow unrestricted local maps and work under two rounding rules, with reuse or with three distinct indices.\par}
\vspace{5pt}
{\large\bfseries\color{ink}Why more distinct symbols can help\par}
Take \(N=2048\) and \(M=4096\). With sixteen distinct symbols our schedule uses four slots per logical row. With 256 distinct symbols it uses sixteen slots. With all inputs different it uses just two. Each new symbol creates both an extra value to inspect and another row that can hold frequencies.
\begin{center}
\begin{tikzpicture}[x=1.065cm,y=.177cm,font=\small\sffamily]
\foreach \y in {0,4,8,12,16}{
  \draw[ink!14] (0,\y) -- (11,\y);
  \node[anchor=east,text=muted] at (-.1,\y){\y};
}
\foreach \x/\z in {0/1,2/4,4/16,6/64,8/256,10/1024,11/2048}
  \node[below=3pt,text=muted,font=\footnotesize\sffamily] at (\x,0){\z};
\node[anchor=west,text=muted] at (0,18.9){Slots per logical row};
\draw[sea,very thick,domain=0:8,samples=100] plot (\x,{2^(\x/2)});
\draw[mauve,very thick,domain=8:11,samples=100] plot (\x,{2^(12-\x)});
\draw[densely dotted,ink!62] (8,0)--(8,16);
\foreach \x/\y in {4/4,8/16,11/2}{\fill[ink] (\x,\y) circle (2pt);}
\node[anchor=south east,text=sea] at (6.85,13.7){Blocks \(\sqrt D\)};
\node[anchor=west,text=mauve] at (9.03,10.05){Fourier \(M/D\)};
\node[above=1pt,text=ink] at (8,16){\((256,16)\)};
\node[below=17pt,text=muted] at (5.5,0){Distinct symbols \(D\) \textperiodcentered\ logarithmic scale};
\end{tikzpicture}\par
{\footnotesize\color{muted}Figure 1.\quad The continuous minimum. Round upward for the integer capacity.}
\end{center}
Slots measure scheduling capacity in these two algorithms. The network also pays for padding, heads and precision. An interval promise selects the architecture in advance. Its first two layers learn the actual \(D\) and choose a computation within the available space. A network sized by these tests for every \(D\) pays for all sixteen slots even on the all-distinct input.

The five-layer construction and lower bounds come from the \emph{Additive Matching} project~\cite{repo}. Sections~\ref{sec:moments} and~\ref{sec:digits} sharpen the one-layer bound. Section~\ref{sec:decision} treats Boolean outputs. The optimal five-layer cost remains open.

\sect{The problem and the two cost parameters}\label{sec:theorem}
We study the counting version of Match3~\cite{sht}. Let \(N,M\ge1\). For \(x\in\Z_M^N\) write \(n_a=\#\{j:x_j=a\}\) and \(D=\#\{a:n_a>0\}\). The reuse count \(C_i\) is the number of ordered pairs \((j,k)\) with \(x_i+x_j+x_k=0\) in \(\Z_M\). The strict count \(C_i^\circ\) requires \(i,j,k\) to be pairwise distinct. Equal values at different positions remain legal. For example, three zeros and no other inputs give counts \(9\) and \(2\) at each row. Each ordering of two distinct partners counts separately.

A deterministic network has \(H\) heads per layer, row width \(m\), a stored scalar budget of \(p\) bits and depth \(\ell\). Charge \(W=\ell Hmp\). Section~\ref{sec:model} defines the arithmetic. We allow one network per choice of \(N,M\), index policy and promise \(1\le A\le D\le Z\le\min(N,M)\). Define
\begin{align*}
 L&=6\max\{2,\ceil{\log_2\max(N+1,M)}\},&
 c(M)&=\min\{b\ge1\text{ integral}:M\le b(b^2+1)\},\\
 B_*&=\min\{\ceil{\sqrt Z},c(M),\ceil{M/A}\},&
 K_*&=\min\{Z,N+M-2A,\fl{(N+M)/3}\}.
\end{align*}

\begin{thm}[Five layers]\label{thm:five}
For either policy a single position-free network returns all requested counts on the interval, under either rounding rule. It has
\[
 H=192(L+1)+1,\qquad m=H\bigl(2(L+3)+3B_*+48\bigr),\qquad p=768L.
\]
Thus \(W\le10^{10}(B_*+L)L^3\). The integer \(B_*\) is the smallest capacity for which every promised input satisfies \(D\le B_*^2\) or \(M\le B_*D\).
\end{thm}

\begin{thm}[One layer]\label{thm:one}
For either policy, both rounding rules admit a two-head network with \(p=768L\) and
\[
 m=14+2\min\{2K_*,\,\ceil{2(N+M)/L}\}.
\]
Conversely, with exact means and nondecreasing quantizers attaining at most \(2^p\) levels per coordinate before head mixing, every one-layer solution satisfies
\[
 K_*\le 1536Hmp+6.
\]
For internal floors with the individual tick bound of Section~\ref{sec:lower} the corresponding inequality is \(K_*\le12H(m+1)(p+\ceil{\log_2 N}+2)+6\).
\end{thm}

\lead{A separation with no duplicate inputs.}
At \(M=2N\) and \(D=N\ge2\), we have \(K_*=N\) and \(B_*=2\). With quantized exact means the optimal one-layer cost is \(\Theta(N)\), while five layers suffice at \(O(\log^4 N)\). Allowing all diversities keeps the one-layer optimum linear and gives a five-layer upper bound of \(O((N^{1/3}+L)L^3)\).

\refguide{See \code{CubeModel.certified} and \code{DiversityModel.band} for five layers, \code{WindowPowers.upper} and \code{DigitLayer.upper} for one, and \code{HistogramLower.lower}, \code{WindowModel.lower} and \code{WindowModel.fixed} for the converse bounds.}

\sect{How identical rows obtain addresses}\label{sec:model}
A shared embedding maps \(x_i\) to a row in \(\rr^m\). Each head uses three square projections to form queries, keys and values, with scores given by the query--key dot products. Each head is rounded separately. The sum of the resulting vectors feeds a shared row map. A shared final map gives the integer count. No position, extra row or residual channel is available. The row maps, including their local running time and description size, are unrestricted. Equal symbols therefore have identical states by induction. We call each such class a logical row.

\lead{Rounding rules.}
Set \(R=2^L,\ S=R^{192}\) and \(Q(y)=\fl{Sy}/S\), also on negative inputs. For a score vector \(s\) and real value coordinate \(v\), the output-rounded rule returns
\[
 Q\left(\frac{\sum_j e^{s_j}v_j}{\sum_j e^{s_j}}\right).
\]
The internal rule uses \(e_j=Q(\exp s_j)\), \(Z_s=\sum_j e_j\) and returns
\[
 \sum_j Q\bigl(Q(e_j/Z_s)v_j\bigr).
\]
The quotient at zero total mass is zero. Scores are unshifted. In particular, subtracting a maximum before the internal floors would define a different primitive. Complex notation always denotes two real coordinates.

\lead{A reliable read.}
For integral labels \(u,v\), the score
\[
 -192L(u-v)^2=(-192Lu^2,384Lu,-192L)\cdot(1,v,v^2)
\]
selects equality. Every off-class exponential is below \(1/S\). For a nonempty class of known size \(c\), multiply its returned mean by \(c\) and round to the nearest integer. For integer payloads in \([0,R]\), the error before this final rounding is below \(1/4\). Indeed, with internal floors the unscaled error is at most \(NR/S\). With an exact mean the extra mass and denominator perturbation cost at most \(2NR/S\), followed by one tick. Since \(c,N\le R\), both estimates suffice. A constant integer payload on the class is recovered directly by rounding the mean.

\lead{Pass 1.}
At bit \(t\) a row of value \(a\) uses the label \(\fl{a/2^{t+1}}\). Two indicator columns count the two children of that prefix. All \(L\) heads run simultaneously. Starting with \(N\) at the empty prefix, the row descends locally from the high bit to the low bit, recovering its multiplicity \(n_a\). A further equality read copies the symbol.

\lead{Pass 2.}
Repeat both child indicators, also sending each multiplied by \(\fl{(N+1)/n_a}\) on copies of \(a\). The unweighted columns recover parent sizes as in pass 1. On a child cell with support \(U\), the recovered weighted sum is
\[
 Y=(N+1)|U|-\sum_{a\in U} ((N+1)\bmod n_a).
\]
The loss is at most \(N\), so \(\ceil{Y/(N+1)}=|U|\). Adding the two child answers at the root gives \(D\). The smaller sibling cells along a path partition the smaller symbols, giving the zero-based rank \(r(a)\). Every rank occurs. Copies of one value receive identical states.

\refguide{\code{MeanOps.scaled}, \code{MeanOps.copy\_eq}, \code{RankInit.correct} and \code{RankInit.onto}.}

\sect{Sparse inputs and the first crossing}\label{sec:sparse}
Assume \(D\le B^2\). Represent residues by integers in \([0,M)\) and set
\(G=\fl{\sqrt D}\), \(b=\ceil{D/G}\).
Group the sorted support into blocks of \(b\) consecutive ranks. There are exactly \(G\) nonempty blocks and \(b\le G+2\le B+2\). Indeed, write \(D=G^2+u\) with \(0\le u\le2G\). For \(u=0,\ 1\le u\le G,\ G<u\le2G\), the capacities are \(G,G+1,G+2\), respectively, and \((G-1)b<D\) in all three cases.

\lead{Pass 3.}
A uniform head gives, after scaling, each block population, last-rank multiplicity and sum of values at that rank. Division gives each maximum \(E_g\). The ordinary sum of a matching triple must be \(t\in\{0,M,2M\}\). For each block triple \(q=(q_1,q_2,q_3)\) with minimum zero, look along
\[
 q+s(1,1,1),\qquad 0\le s<G-\max_j q_j .
\]
Keep the first step where the three block maxima sum to at least \(t\). All earlier triples are too small. At every later step the three actual values strictly exceed the earlier maxima in their respective coordinates. Hence at most one step can contain a match.

Subtract the smallest block index. Use the first minimum to choose a face \((0,u,v)\), \((u,0,v)\) or \((u,v,0)\). Assign the job to rank \(Gu+v<G^2\le D\) in one of nine lanes indexed by face and \(t/M\). A failed request may read \((0,0,0)\). Count a match only if its actual blocks and sum reproduce the worker and lane. This resolves ties and leaves ranks at least \(G^2\) idle.

\lead{Pass 4.}
An equality read for a requested block collects a marker and the symbol in the columns for each offset. Its known population yields \((n_y,n_y y)\), which distinguishes unused offsets from the symbol zero. For each target \(a\) in the first block, check ordered pairs \(y,z\) in the other two. A valid triple assigned to this job contributes \(n_y n_z\) with reuse. Under strict indices its weight is
\[
 (n_y-\ind{y=a})_+\,(n_z-\ind{z=a}-\ind{z=y})_+ .
\]
The second factor also removes the chosen first partner. Other reads supply the worker multiplicity and the sender populations for each lane and destination, known from the endpoints.

\lead{Pass 5.}
Let \(f_y\) total the contributions of logical worker \(y\) to one output and set \(T=N^3+1\). Its \(n_y\) copies each scale their lane values by \(\fl{T/n_y}\). One head per lane selects the target block. Multiply by that lane's sender population and round. For an empty class query the receiver's own outgoing label and record zero. Sum all lanes. With \(F=\sum_y f_y\) the result is
\[
 TF-\sum_y f_y(T\bmod n_y).
\]
The loss is at most \(NF\le N^3<T\). One ceiling division by \(T\) recovers \(F\) exactly. The largest scaled payload is at most \(N^2T\le R\).

\refguide{\code{Owner.identifies}, \code{SmallBank.sizes}, \code{TrimWire.exact}, \code{SmallCount.after\_rank} and \code{PortSparse.correct}. For related 3SUM partitions see~\cite[Lemma~3.2]{mr}.}

\sect{Dense inputs and a shared reference}\label{sec:dense}
Suppose \(M\le BD\). Assign rank \(r\) the frequencies \(r+cD<M\) for \(0\le c<B\). A Fourier sum is unnormalized and generally complex. We first explain how normalized positive attention produces it, using an existing row as a reference.

\lead{Pass 3.}
Read rank zero to find the minimum \(a\) and its multiplicity \(n_a\). Put \(z_j=x_j-a\bmod M\) and \(A_j=\ind{x_j=a}/n_a\). The \(A_j\) sum to one and are supported on sources \(z_j=0\). The same reference works for \(2z_j\bmod M\) and for ranks \(r_j=r(x_j)\). At a score that vanishes on these copies, the reference mean before rounding is the reciprocal of the total mass. Dividing another mean by it recovers the unnormalized sum. The copies of \(a\) still carry their ordinary data.

\lead{Approximating a character.}
Write \(\chi_u(z)=\exp(2\pi\ii uz/M)\). For \(0\le u,z<M\), set
\[
 T(u,z)=\sum_{t=0}^{L-1}\mathrm{bit}_t(u)\,(2^t z\bmod M),\qquad
 \theta=\frac{T(u,z)}{4LM}.
\]
Then \(T\equiv uz\pmod M\) and \(0\le\theta\le1/4\). Put \(w=8\pi\ii L\), \(v=e^{-\theta}\). Since \(v^{-w}=\chi_u(z)\), expand \((1-(1-v))^{-w}\) through degree \(48L\) in \(1-v\), then collect powers of \(v\). This gives
\[
 \left|\chi_u(z)-\sum_{h=0}^{48L}\alpha_h e^{-h\theta}\right|\le R^{-10},
 \qquad \sum_h|\alpha_h|\le2R^{128}.
\]
Indeed, the coefficient of \((1-v)^j\) has magnitude at most
\(\binom{32L+j-1}{j}\le2^{32L+j}\) by the rising factorial formula. Since \(1-v\le1/4\), the omitted tail is bounded by \(2^{32L}\sum_{j>48L}2^{-j}=R^{-16}\). Expanding \((1-v)^j\) costs \(2^j\) in coefficient norm, so the retained sum costs at most \(2^{32L}\sum_{j=0}^{48L}4^j<2R^{128}\).

\lead{Stability of normalization.}
Head \(h\) uses the query bits multiplied by \(Q(-h/(4LM))\) and the integer keys in \(T\). Write \(E_j\) for the exponential of this score, floored only under the internal rule. Then \(E_j\) differs from \(e^{-h\theta_j}\) by at most \(R^3/S\). Indeed the slope loses at most one tick and the exponential is 1-Lipschitz on the nonpositive axis. Thus \(1\le Z_s=\sum_j E_j\le R\) since the reference scores zero.

For a real payload \(v_j\) bounded by \(4R^2\), multiplying the returned coordinate by \(Z_s\) costs at most \(R^6/S\) in error against \(\sum_j E_jv_j\). Each internal probability floor costs at most \(4R^2/S\) per term and its product floor costs \(1/S\). The exact-mean primitive has just the output floor. Including the change in exponentials yields error at most \(R^8/S\). The rescaled reference column with values \(Q(A_j)\) lies within \(R^8/S\) of one.

\refguide{\code{PhaseKernel.kernel\_error}, \code{PhaseKernel.weight\_budget}, \code{RankCenter.reference}, \code{AnchorRaw.scaled}, \code{AnchorRaw.signal} and \code{AnchorRaw.flag}.}

\sect{Two transforms for all target rows}\label{sec:synthesis}
The ideal real numerator in Section~\ref{sec:dense} has magnitude at most \(4R^3\). Dividing by the measured reference and rounding each component hence costs at most \(R^{-170}\) per complex exponential sum. For example, with \(\eta=R^8/S\) the two components together cost at most \(2((1+4R^3)\eta/(1-\eta)+1/S)\). The coefficient norm then absorbs these errors. Flooring the coefficients and the final real and imaginary parts costs at most \(2(48L+1)(4R^3+1)/S+2/S\). For complex signals of magnitude at most \(V\le4R^2\), the resulting transform obeys
\begin{equation}\label{eq:transform}
 \left|\widehat F(u)-\sum_j\chi_u(z_j)v_j\right|
 \le 2R^{-24}+NV R^{-10}.
\end{equation}

\lead{Pass 4.}
A logical worker of rank \(r\) queries \(r\) on every offset. Put \(Q(\chi_{cD}(z_j))\) in value column \(c\), with \(Q\) applied componentwise. The ideal output is
\[
 F_{r+cD}=\sum_j\chi_r(z_j)\chi_{cD}(z_j)=\sum_j\chi_{r+cD}(z_j).
\]
The offset belongs in the value vector. All offsets share the same probabilities. We use only the valid frequencies in the next pass.

\lead{Pass 5.}
Row \(j\) sends \(Q(g(\widehat F_{r_j+cD})/n_{x_j})\) for a valid frequency and zero otherwise. The reference stays active even for padded columns. Use ranks as sources, query \(u\), multiply the returned column \(c\) by \(Q(\chi_u(cD))\), then sum over columns and divide by \(M\). In exact arithmetic, the copies cancel the divisor and every frequency occurs once. The result is
\[
 \frac{1}{M}\sum_{f=0}^{M-1}\chi_u(f)g(F_f).
\]
Use three simultaneous jobs with the following sources in pass 4. All congruences are modulo \(M\).
\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
Job & Source & Query \(u\) & \(g(y)\) & Counted equation\\
\midrule
\(C_i\) & \(x_j-a\) & \(x_i+2a\) & \(y^2\) & \(x_i+x_j+x_k=0\)\\
\(U_i\) & \(x_j-a\) & \(2x_i+a\) & \(y\) & \(2x_i+x_j=0\)\\
\(V_i\) & \(2(x_j-a)\) & \(x_i+2a\) & \(y\) & \(x_i+2x_j=0\)\\
\bottomrule
\end{tabular}
\end{center}
Character orthogonality gives the last column. The equalities \(i=j,i=k,j=k\) have sizes \(U_i,U_i,V_i\) among the valid pairs. Their pairwise and triple intersections all coincide. Thus
\[
 C_i^\circ=C_i+2\ind{3x_i=0}-2U_i-V_i.
\]

\lead{Recovering the integers.}
Equation~\eqref{eq:transform} with \(V=2\) and the input phase floors give forward error at most \(R^{-7}\). As \(|F_f|\le N\le R\), the sent payload has error at most \(R^{-5}\) and magnitude at most \(4R^2\). Applying~\eqref{eq:transform} a second time gives error at most \(2/R^4\) per column, rising to \(5/R^4\) after modulation. The total error after the final floor is at most \(R^{-10}+5B/(MR^4)<1/2\) for \(B\le M\). Round each job separately before taking the integer combination.

\refguide{\code{AnchorBank.error}, \code{RankPacking.split}, \code{RankReadout.close}, \code{RankMargins.final}, \code{RankJobs.correct} and \code{RankStack.counting}.}

\sect{One layout for an interval of support sizes}\label{sec:capacity}
\lead{Compiling the reads.}
Use \(192(L+1)\) ordinary heads and a control head. Each head receives \(L+3\) query and \(L+3\) key coordinates and \(3B+48\) value coordinates. The projection matrices select these coordinates, aligning query and key slots and keeping different heads' outputs disjoint. Consequently summing the heads preserves the full answers. Each intermediate record represents a row decoder composed with the next encoder. Any state needed later is copied through attention.

The prefix reads require \(L+1\) heads. The widest sparse pass uses 27 block fetches, two copies, a read of the worker's own multiplicities and three uniform reads for the nine destination histograms. Each job occupies at most \(B+3\) slots including padding. The dense path uses at most \(3(48L+2)\) heads with \(2B+6\) payload coordinates each. All rows know \(D\) after pass two. Each of the three remaining passes transmits a common bit in a uniform head, so the subsequent local map knows which kind of answer it received. Padded endpoint slots may repeat the last endpoint. No job uses them as new blocks.

The stored scalar alphabet is contained in
\[
 \{z/S:z\in\Z,\ |z|\le 2^{384L}\}.
\]
For example, queries and integer keys have magnitude at most \(R^{10}\), partial dot products are bounded by \((L+3)R^{20}\le R^{22}\), and payloads by \(4R^2\). The trace bound covers matrices, layer rows, projections, logits, head answers and sums over heads. It excludes local computations and exact intermediates inside the attention primitive. The alphabet fits \(768L\) bits. Substituting \(H\le289L\) and \(2(L+3)+3B+48\le29(B+L)\) proves the cost bound of Theorem~\ref{thm:five}.

\lead{Exact capacity within this schedule.}
For a single support size, the least capacity under the two tests is
\[
 b(M,D)=\ceil{\min\{\sqrt D,M/D\}} .
\]
Suppose \(Z>B^2\). The first promised size requiring the dense branch is \(d_0=\max(A,B^2+1)\). That branch covers all remaining sizes exactly when \(M\le Bd_0\). Thus an interval is covered if and only if
\[
 Z\le B^2\qquad\text{or}\qquad M\le B(B^2+1)
 \qquad\text{or}\qquad M\le BA .
\]
Every size in the interval occurs by cycling through that many symbols. Taking the smallest admissible \(B\) yields \(B_*\), completing Theorem~\ref{thm:five}.

Without advice this gives \(U=\min(\ceil{\sqrt N},c(M))\). Here \(c(M)\le\ceil{\sqrt M}\), so the restriction \(D\le M\) causes no extra term. Setting \(V=\min(\sqrt N,M^{1/3})\) gives \(\ceil V-1\le U\le\ceil V\), since \(b^3\le b(b^2+1)\le(b+1)^3\). At \(N=5,M=10\), four or fewer symbols fit the block path at \(B=2\), while five symbols supply ten Fourier slots. Rounding \(V\) up would allocate three.

\refguide{\code{PortCompiler.dimensions}, \code{PortTrace.fits}, \code{CubeModel.budget}, \code{DiversityBand.iff\_inputs}, \code{DiversityModel.necessary} and \code{DiversityScale.lower}.}

\sect{One layer with positive power sums}\label{sec:moments}
Write \(P_0=N+M\). A histogram of diversity \(D\) differs from the zero histogram in \(D\) places. It differs from the all-ones histogram in at most \(M-D\) missing and \(N-D\) repeated symbols. Put
\[
 K(D)=\min(D,P_0-2D).
\]
The increasing and decreasing terms meet at \(P_0/3\). The maximizing diversity on the promised interval and the resulting peak can be taken as
\[
 D_*=\max(A,\min(Z,\fl{P_0/3})),\qquad
 K_*=\min(Z,P_0-2A,\fl{P_0/3}).
\]

\begin{lem}[A single sketch for the interval]\label{lem:positive}
Choose a prime \(P>N\) with \(M\le P\le R\). The \(2K_*\) field elements
\[
 s_t=\sum_j x_j^t\pmod P,\qquad 1\le t\le 2K_*,
\]
uniquely determine a promised histogram.
\end{lem}

\begin{proof}
Let \(f,g\) be two candidates, write \(s=D_f+D_g\), and let \(J=\{a:f_a\ne g_a\}\). Taking the union of their supports and, separately, the union of their deviations from one gives
\[
 |J|\le\min(s,2P_0-2s)
 \le\min(2Z,2P_0-4A,\fl{2P_0/3})\le2K_*+1 .
\]
Degree zero is already known, since the input has length \(N\). If the sketches agree, then \(\sum_{a\in J}(f_a-g_a)a^t=0\) in \(\mathbb F_P\) for \(0\le t\le2K_*\). If \(J\) is nonempty the first \(|J|\) equations are a square Vandermonde system with distinct nodes. All differences vanish in the field and hence as integers because \(N<P\). The conclusion also holds for \(J=\varnothing\).
\end{proof}

\lead{Why start at one?}
The earlier construction~\cite{repo} sends powers starting at zero and takes \(2\min(Z,P_0-2A,\fl{(P_0+1)/3})\) columns. Lemma~\ref{lem:positive} saves two when the rounded quantity exceeds \(K_*\). At \(N=2,M=3,[A,Z]=[1,2]\), simply keeping degrees zero and one fails on \((1,1)\) and \((0,2)\). Degrees one and two distinguish them over \(\mathbb F_5\), with observations \((2,2)\) and \((2,4)\).

\lead{Realization by two heads.}
A prime in the stated range exists by Bertrand's postulate applied to \(\max(2,N,M)\), using \(R\ge\max(2,N,M)^6\). A uniform head returns the means of the integer representatives of the powers modulo \(P\). Multiply by \(N\), round and reduce modulo \(P\). The integer recovery argument of Section~\ref{sec:model} applies. An equality head copies the target value. The local map selects a compatible histogram and evaluates the weights from Section~\ref{sec:sparse}. This inverse may be expensive. For fast transposed Vandermonde routines when the nodes are known, see Bringmann, Fischer and Nakos~\cite[Theorem~5]{bfn}. There are two heads with three query and three key coordinates each and \(2K_*+1\) payload columns per head, giving \(m=4K_*+14\). This proves the moment option of Theorem~\ref{thm:one}, including \(K_*=0\).

\refguide{\code{HistogramWindow.maximum} and \code{WindowModel.upper} give the previous allocation. The addendum proves \code{WindowPowers.bound}, \code{WindowPowers.recover} and \code{WindowPowers.upper}.}

\sect{Small digits give a linear one-layer cost}\label{sec:digits}
The moment method is economical when \(K_*\) is small. When \(M\) and \(K_*\) are both of order \(N\), its cost is \(O(N\log N)\). We remove the logarithm by spreading an integer sum over several coordinates. No large coefficient appears in the network.

\begin{lem}[Digit table]\label{lem:digits}
Let \(N,M,\lambda,t\ge1\) be integers with \(\lambda t\ge2(N+M)\). There are digits \(d_j(a)\in\{0,\ldots,2^\lambda-1\}\) for \(0\le a<M,\ 0\le j<t\) such that the vector \((\sum_i d_j(x_i))_{j<t}\) determines the entire histogram of every input of length \(N\).
\end{lem}
\begin{proof}
There are \(J=\binom{N+M-1}{N}\le 2^{N+M-1}\) histograms. Choose weights \(w_a\) independently and uniformly in \([0,Q_0)\cap\Z\), where \(Q_0=2^{2(N+M)}\). For two different histograms \(f,g\), select \(a\) with \(f_a\ne g_a\) and condition on all weights except \(w_a\). The equation \(\sum_c (f_c-g_c)w_c=0\) permits at most one remaining choice. The probability of any collision is at most \(J^2/Q_0<1\).

Fix a successful table. With \(b=2^\lambda\), write \(w_a=\sum_{j<t}b^j d_j(a)\), possible since \(Q_0\le b^t\). The column sums \(s_j\) satisfy
\[
 \sum_{j<t} b^j s_j=\sum_i w_{x_i}=\sum_a n_a w_a .
\]
Thus equal column sums force equal histograms. Carries cause no ambiguity, even when \(s_j\ge b\).
\end{proof}

This is the classical distinct-multiset-sums property of \(B_N\) sets~\cite{sidon}. The collision argument adapts the integer table in~\cite{bucket}. The additional step here is to transmit its digits within the same finite-precision attention model.

\lead{Realization and cost.}
Set \(\lambda=L,\ t=\ceil{2(N+M)/L}\). A uniform head returns digit means, and an equality head carries \(x_i\). Section~\ref{sec:model} recovers the \(s_j\) by scaling by \(N\) and rounding. An unrestricted finite lookup maps these sums and the copied target to the count, using the same weights as in Section~\ref{sec:sparse}. Evaluating the large integer in the proof is unnecessary. With \(t+1\) payloads per head,
\[
 W=2\cdot 2(t+7)\cdot768L\le6144(N+M)+24576L .
\]
We choose the cheaper of the two networks before seeing the input. This completes the upper bound of Theorem~\ref{thm:one}. At \(N=2048,M=4096,D=N\) we have \(L=72\) and \(t=171\). The digit network has width \(356\) and the moment network width \(8206\). Neither construction bounds the size of the lookup table.

\refguide{\code{DigitSketch.short\_table}, \code{DigitSketch.exists\_table}, \code{DigitLayer.observe}, \code{DigitLayer.count}, \code{DigitLayer.trace}, \code{DigitLayer.price} and \code{DigitLayer.upper}.}
\sect{A hard family at the promised diversity}\label{sec:lower}
Fix a maximizing diversity \(D\) from Section~\ref{sec:moments}. We need only the count at one designated zero row. Set \(r=\max(0,\fl{(K_*-1)/6})\), so \(K_*\le6r+6\). If \(r=0\) the lower bounds are immediate. Otherwise \(6r+1\le K_*\le D\le M\). Alice and Bob receive \(r\)-bit strings and choose one private symbol each for \(1\le j\le r\).
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Private bit & Alice's symbol & Bob's symbol\\
\midrule
One & \(j\) & \(-j\)\\
Zero & \(r+j\) & \(-(2r+j)\)\\
\bottomrule
\end{tabular}
\end{center}
All values are modulo \(M\). The region \(\pm\{1,\ldots,3r\}\) consists of \(6r\) distinct nonzero elements. The private rows are all different, and their inverse pairs occur exactly at common one bits. The other rows must fix the diversity without concealing the change in count.

\lead{Case 1.}
If \(M-D\ge4r\), choose \(D-2r\) fixed symbols outside the region, including zero. This is possible since \(M-6r\ge D-2r\). Pad with \(N-D\) additional zeros. There is no private--fixed inverse pair.

\lead{Case 2.}
If \(M-D<4r\), then \(N-D\ge2r\) because \(N+M-2D\ge6r+1\). Choose \(D\) fixed symbols including the entire region and zero, each once. Add \(N-D-2r\) zeros. Each private row has one fixed inverse, contributing a total of \(4r\) mixed ordered pairs independently of the bits.

In both cases the reuse count is a public baseline plus twice the number of common ones. At target zero, excluding the target and the diagonal removes only pairs of zeros and pairs of a self-inverse symbol with itself. All such copies are public. Thus either count decides intersection on a fixed-diversity family, even for one target.

\lead{Internal floors.}
Assume the integers obtained by multiplying each \(e_j\) and each summand \(Q(Q(e_j/Z_s)v_j)\) by \(S\) have magnitude at most \(2^p\) on the promise. Write \(\lambda=p+\ceil{\log_2 N}+2\). Assign public positions to one side. Each partial sum has magnitude at most \(N2^p\). Each party sends the partial mass for each head, making the denominators public. Each then sends its partial sums of the actual weighted ticks for all head coordinates. This costs at most \(2H(m+1)\lambda\) bits and determines the output.

On the \(2^r\) complementary input pairs \((a,\bar a)\), the deterministic transcripts must all differ. Otherwise two pairs with the same transcript would have the same transcript on both crossed pairs, one of which intersects. Therefore \(r\le2H(m+1)\lambda\). This proves the internal-floor lower bound of Theorem~\ref{thm:one}. Its hypothesis concerns individual numerical magnitudes. A bound on the number of distinct final outputs alone would not justify transmitting small integer sums.

\refguide{\code{OrbitFrame.supply}, \code{OrbitInput.diversity}, \code{OrbitInput.count}, \code{HistogramGrid.lower} and \code{WindowModel.fixed}.}

\sect{Exact softmax means and the depth gap}\label{sec:compare}
For a fixed target the private rows contribute separate numerators and denominators. A threshold test on one exact mean can be implemented by a comparison between real quantities held by the two parties, since
\[
 \frac{a+b}{c+d}\ge t\quad\Longleftrightarrow\quad a-tc\ge td-b
 \qquad(c+d>0).
\]
At most \(2^p\) outputs are attained by each nondecreasing scalar quantizer. On the finite hard family, each upper interval of output ranks has a least qualifying input mean unless it is empty. Binary search therefore identifies a coordinate in at most \(p\) comparisons, including ties. A depth \(h=Hmp\) comparison tree suffices for the full output at the target. This argument uses quantization before any mixing of different heads' exact answers.

\begin{lem}[Comparison bound]\label{lem:clv}
A deterministic real-comparison tree deciding intersection of two \(r\)-bit strings in depth \(h\) satisfies \(r\le256h\).
\end{lem}
\begin{proof}
The asymptotic comparison bound follows from Chattopadhyay, Lovett and Vinyals~\cite[Lemmas~3.5 and~3.7]{clv}. We give explicit constants. In a rectangle with side sizes \(a,b\) and \(z\) disjoint pairs, a correct tree satisfies
\[
 z^9\le 16^r\,100^{9h}(ab)^5.
\]
Induct lexicographically on \((h,a)\). If \(ab\le2^r\) use \(z\le ab\). At a constant leaf, either \(z=0\) or all pairs are disjoint. In the latter case union is injective on the rectangle, since two different decompositions of the same union would yield an intersecting crossed pair. Hence \(ab\le2^r\).

Suppose the inequality fails. Then \(a\ge2\). For a first comparison \(f\ge g\), split the first side by its sorted \(f\) scores in halves, of sizes differing by at most one. Choose the split value \(w\) as the last lower score, breaking ties by order. Split the second side at \(g\le w\) versus \(g>w\). In the upper--lower and lower--upper rectangles the comparison outcome is known. By induction on depth each contains fewer than \(z/100\) disjoint pairs, allowing an empty rectangle.

Each of the other rectangles has fewer first-side inputs. With side fractions \(u,v\) its mass is at most \(z(uv)^{5/9}\) by induction at the same depth. Since \(uv\le2/3\), we have \((uv)^{5/9}\le (2/3)^{1/18}(u+v)/2\le0.49(u+v)\). The two sums \(u+v\) together give two. The four rectangles contain strictly fewer than \(z\) disjoint pairs, a contradiction.

At the root \(a=b=2^r,\ z=3^r\), whence \((19683/16384)^r\le100^{9h}\), giving \(r\le256h\) since \((19683/16384)^{256}>100^9\).
\end{proof}
Thus \(K_*\le6r+6\le1536Hmp+6\), proving Theorem~\ref{thm:one}. Even position-dependent scores and values are allowed if each sender uses only its own input and public data at the fixed target. When \(M=2N\), \(Z=N\), we have \(K_*=N\) for every \(A\), and Section~\ref{sec:digits} gives \(W=O(N)\). This proves the stated one-layer optimum.

\refguide{\code{RankCode.code}, \code{RatioProtocol.simulate}, \code{GT.cap}, \code{GT.lower}, \code{HistogramLower.lower} and \code{WindowModel.lower}.}

\sect{Which gaps survive a Boolean output?}\label{sec:decision}
A count can reveal an intersection by increasing from two to four. A Boolean output cannot detect that change. Two other families from~\cite{repo} explain when a one-layer cost gap persists for the existence test \(C_i>0\) or \(C_i^\circ>0\).

\begin{cor}[Distinct inputs]\label{cor:bits}
On \(D=N\), with either index policy, the optimal one-layer cost for Boolean answers is \(\Theta(N)\) at \(M=3N\) for monotonically quantized exact means. For internal floors under the individual tick bound of Section~\ref{sec:lower}, \(m\ge1\) and \(p\ge\ceil{\log_2 N}\), it is \(\Theta(N)\) at both \(M=2N\) and \(M=3N\). In each case five layers suffice at \(O(\log^4 N)\).
\end{cor}
\begin{proof}
The digit construction costs \(O(N)\) here. Its scores are nonpositive and its value entries are in \([0,R]\). Thus each internal exponential and each weighted summand has at most \(SR\) ticks in magnitude, well within the stated bit allowance. The five-layer construction needs at most \(M/N\) slots. Threshold each exact count at zero.

\emph{Exact means at \(M=3N\).} For \(N\ge5\) take \(r=\fl{(N-5)/2}\), \(c=r+1\). Use the \(2r\) private symbols of Section~\ref{sec:lower} and the \(N-2r\) public symbols
\[
 3c,3c+1,\ldots,N+r+2 .
\]
These are distinct and lie strictly between \(3r\) and \(M/2\), so none has a partner summing to zero among the centered symbols. Subtract \(c\) modulo \(M\) from every symbol, taking the first public one as target. Its new value is \(2c\). A triple with this target sums to zero exactly when the two centered partners sum to zero. Such a pair occurs precisely for a common one bit, and then uses two private positions. Lemma~\ref{lem:clv} gives \(N\le 2r+6\le512Hmp+6\).

\emph{Internal floors for \(M\ge2N\).} Take \(N\ge2\), \(r=\fl{(N-2)/2}\), \(F=N-2r\). Use public values \(0,\ldots,F-1\) with target one. For bits \(a_j,b_j\) at \(0\le j<r\), use the private values
\[
 F+2j+a_j,\qquad M-1-(F+2j+1-b_j).
\]
The public and left values are below \(N\). The right values are at least \(M-N\). All \(N\) are distinct. A pair summing to \(M-1\) must use one from each private side, and exists exactly at a differing bit. On the \(2^r\) equal-string inputs all transcripts in Section~\ref{sec:lower} must differ, since crossing two would change the answer. Thus
\[
 N\le4H(m+1)(p+\ceil{\log_2 N}+2)+3\le32Hmp+3 .
\]
Equality can be decided with two real comparisons. This last argument depends on the bounded integer messages.
\end{proof}

\refguide{\code{DecisionLine.correct}, \code{DecisionLower.lower}, \code{HalfLine.lower}, \code{DecisionGap.triple}, \code{DecisionGap.ticks}, \code{DecisionGap.safe}, \code{DecisionGap.one} and \code{DecisionGap.five}.}
\sect{Consequences and scope}\label{sec:scope}
\lead{Uniform depth separation.}
If \(K_*\ge4\), put \(b=\ceil{\sqrt{K_*}}\ge2\). Each promised \(D\le K_*\) passes the sparse test. For \(D>K_*\), the inequality \(K(D)\le K_*\) implies \(M+N-2D\le K_*<D\). Since \(N\ge D\), this gives \(M<2D\le bD\). Hence \(B_*\le b\) for the whole interval. For polynomial \(M\) and \(K_*\ge N^\eps\) with any fixed \(\eps>0\), the five-layer cost is \(o(K_*)\), uniformly over these intervals. The one-layer exact-mean bound is \(\Omega(K_*)\). These statements compare costs for exact counts. When \(2D>M\), for example, the support and its reflection about any required sum must overlap. With reuse, every Boolean answer is then positive.

\lead{How much advice helps?}
When \(Z\le2A\) the interval capacity is within a factor of two of \(b(M,D)\) for every promised \(D\). Indeed, if \(D\le b^2\), then \(Z\le2D\le(2b)^2\). If \(M\le bD\), then \(M\le2bA\). Giving \(\fl{\log_2 D}\) in advance therefore suffices to select a network, using \(O(\log\log N)\) bits of advice. Without advice the network can still branch internally, but the full selected width is charged.

\lead{What changes at large moduli?}
The continuous terms cross at \(D=M^{2/3}\). For \(M>N^{3/2}\) the crossing lies beyond the available rows. At \(M=N^4\), a specialized implementation uses radix \(\fl{\sqrt N}+1\) and eight digits. Its 33 heads, width \(33(3(\fl{\sqrt N}+2)+45)\) and precision \(768L\) give \(O(\sqrt N\log N)\) in five passes~\cite{repo,study}. The first reference proves the stage bounds. The second supplies the matrix realization. We obtain no improvement of the square-root exponent at this modulus.

\lead{What the linear regime tells us.}
More generally, if \(M=O(N)\) and \(K_*=\Omega(N)\), the exact-mean one-layer cost is \(\Theta(N)\). In particular at \(M=2N\) the lower bound already holds on distinct inputs with one public zero target. For \(N\ge2\), \(L\le6N\) here, so the no-promise digit construction costs at most \(165888N\). The two-slot five-layer bound here uses the distinctness promise. A network designed for the full interval may still run the dense branch on those inputs, but its charged width is larger.

\lead{A guide to the bounds.}
The table is for exact counts with output rounding as \(N\) grows. Two entries in one cell give the current lower and upper bounds. The five-layer column always gives an upper bound. The last row uses the specialized implementation.
\begin{center}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
Modulus & Diversity & \(B_*\) & One layer & Five layers \\
\midrule
\(2N\) & \(D=N\) & \(2\) & \(\Theta(N)\) & \(O(\log^4 N)\)\\
\(3N\) & \(D=N\) & \(3\) & \(\Theta(N)\) & \(O(\log^4 N)\)\\
\(2N\) & any & \(\Theta(N^{1/3})\) & \(\Theta(N)\) & \(O(N^{1/3}\log^3 N)\)\\
\(N^4\) & any & \(\ceil{\sqrt N}\) & \(\Omega(N),\,O(N\log N)\) & \(O(\sqrt N\log N)\)\\
\bottomrule
\end{tabular}
\end{center}

\refguide{\code{DiversityBand.near}, \code{WindowGap.separation}, \code{CountSafe.quartic}, \code{CompactFive.untied\_quartic}, \code{Twice.parameters}, \code{Twice.one}, \code{Twice.lower} and \code{Twice.five}.}

\sect{Related work and proof sources}\label{sec:sources}
\lead{Which task is hard?}
Sanford, Hsu and Telgarsky~\cite[Theorem~7 and Conjecture~19]{sht} ask about Boolean Match3 with reuse. Here we ask for exact counts. The general count reduction detects a change above a possibly positive baseline. Section~\ref{sec:decision} gives separate reductions for the Boolean statements. Likewise the polylogarithmic five-layer construction at \(M=2N,D=N\) uses an input promise. It does not settle the unrestricted scalar-input conjecture.

Kozachinskiy et al.~\cite[Theorem~3.6]{koz} study a one-layer lower bound with infinite precision and a size charge on the readout. Our lower bound instead constrains the number of levels of each head coordinate and permits an arbitrary final decoder. The tick hypothesis for internal rounding is a separate numerical assumption.

\lead{Provenance and verification.}
The five-layer schedule, the count and decision reductions, and the earlier moment allocation are from Volumes II, IV and V of~\cite{repo}. The positive powers and the bounded digit realization refine the one-layer bound. The proof guides identify Lean declarations. The matrix specialization and refinements use additional files beyond the pinned revision. The digit lemma is also used in the companion manuscript \emph{Updating Rows or Writing Tokens for Match3}. The text gives their mathematical arguments. OpenAI Codex drafted and reviewed the synthesis, developed the refinements and checked the proofs in Lean 4.24.0. The literature comparisons and interpretation of the formal models are arguments in prose.

\end{document}